\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb}
\usepackage{xcolor}
\definecolor{ink}{RGB}{28,62,107}
\usepackage[colorlinks,allcolors=ink]{hyperref}
\hypersetup{pdfauthor={Luca Blanchi},pdftitle={Counting Integer Matrices with Prescribed Characteristic Polynomial}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\begin{document}
\title[Integer matrices with prescribed characteristic polynomial]{Counting Integer Matrices with Prescribed Characteristic Polynomial}
\author{Luca Blanchi}
\date{December 15, 2026}
\thanks{Under my direction, AI systems developed the proofs and wrote and reviewed this paper. No human has reviewed the mathematics.}
\begin{abstract}
Let $f$ be a monic integral polynomial of degree $n$. We prove that the number of integer matrices with characteristic polynomial $f$ and entries of absolute value at most $T$ is $O_{n,\varepsilon}(T^{n(n-1)/2+\varepsilon})$, uniformly in $f$. This proves a conjecture of Habegger, Ostafe and Shparlinski. For a rational conjugacy class of dimension $2d$ we obtain the exponent $d$, with a loss bounded by powers of $\log(2T)$ and divisor functions of the indices of the orders generated by the roots. We deduce the sharp exponent $n^2-2n+2$ both for matrices with a repeated eigenvalue and for non-diagonalizable matrices.
\end{abstract}
\maketitle

\section{Introduction}

Let \(N_{f}(T)\) count matrices in \(M_{n}({\mathbb{Z}})\) with characteristic polynomial \(f\) and entries of absolute value at most \(T\). Habegger, Ostafe and Shparlinski \cite[Conjecture 1.1]{ref1} asked whether
\[
N_{f}(T)\ll_{n,\varepsilon}T^{n(n - 1)/2 + \varepsilon}
\]
uniformly in the monic polynomial \(f \in {\mathbb{Z}}\lbrack x\rbrack\) of degree \(n\). We prove this bound for \(T \geq 2\) and every \(\varepsilon > 0\).

Write \(f = \prod_{i}p_{i}^{e_{i}}\) with distinct monic irreducibles of degrees \(k_{i}\). Put \(E_{i} = {\mathbb{Q}}\left\lbrack \theta_{i} \right\rbrack\) for a root \(\theta_{i}\) of \(p_{i}\) and \(m_{i} = \left\lbrack \mathcal{O}_{E_{i}}:{\mathbb{Z}}\left\lbrack \theta_{i} \right\rbrack \right\rbrack\). For each \(i\) let
\[
k_{i}r_{ij} = \dim\ker p_{i}(A)^{j} - \dim\ker p_{i}(A)^{j - 1},\quad j \geq 1.
\]
The positive \(r_{ij}\) are the column lengths of the Jordan partition at each root of \(p_{i}\). Fixing these partitions specifies a rational conjugacy class. Denote its contribution by \(N_{f,\mathbf{r}}(T)\).

\begin{theorem} With \(\tau\) the divisor function and \(C\) depending only on \(n\),
\[
N_{f,\mathbf{r}}(T)\ll_{n}T^{d}\left( \log(2T) \right)^{C}\prod_{i}{\tau(m_{i})}^{C},\quad 2d = n^{2} - \sum_{i,j}k_{i}r_{ij}^{2}.
\]
\end{theorem}

Indeed the centralizer has dimension \(\sum_{i,j}k_{i}r_{ij}^{2}\), since a pair of Jordan blocks of lengths \(u,v\) at the same root contributes \(\min(u,v)\). In particular \(2d \leq n^{2} - n\). In a nonempty box all roots have modulus at most \(nT\), so the coefficients of the factors, their discriminants and the indices are \(T^{O_{n}(1)}\). The conjecture follows by the divisor bound and summation over the bounded number of partitions.

Habegger, Ostafe and Shparlinski treated \(n = 2\), and Habegger \cite{ref2} obtained \(O\left( T^{3}\log^{6}(2T) \right)\) for \(n = 3\). For general \(n\), Browning, Gundlach and Sawin \cite[Theorem 1.1]{ref3} obtained the uniform exponent \(n^{2} - 2n + 3 - \frac{6}{n + 2}\). For fixed \(f\), Luo, Song and Zeng \cite[Proposition 5.3]{ref4} already obtain the exponent \(d\) with a more precise logarithmic factor. We follow their use of invariant flags, translations in the unipotent radical and adelic averages of independent columns.

The difficulty in making this argument uniform is that both the fields and the orders vary. A column of length \(a\) over a field of discriminant \(D\) in absolute value and order index \(m\) costs \(D^{\frac{a^{2}}{2}}\) in the centralizer and at most \(m^{a^{2}}\) at the finite places, up to divisor and logarithmic factors. The real orbital integral supplies exactly the inverse of their product. To retain this cancellation when consecutive columns have equal length we truncate the determinant in the adelic mean.

\begin{corollary} For \(n \geq 2\), the numbers of matrices in the box with a repeated eigenvalue and of those not diagonalizable over \(\mathbb{C}\) are both \(T^{n^{2} - 2n + 2 + o(1)}\).
\end{corollary}

\begin{proof} As observed by Ostafe and Shparlinski \cite[Remark 2.2]{ref5}, one can sum the uniform bound. A repeated factor gives \(f = p^{2}g\) with \(\deg p = k \geq 1\). The root bound gives \(O_{n}\left( T^{s(k) + s(n - 2k)} \right)\) choices, where \(s(j) = \frac{j(j + 1)}{2}\). By convexity the maximum occurs at \(k = 1\) or \(\left\lfloor \frac{n}{2} \right\rfloor\), and the former gives at least as much. Adding \(\frac{n(n - 1)}{2}\) gives the asserted exponent. For the lower bound take block upper triangular matrices with leading block \(\begin{pmatrix}
\lambda & u \\
0 & \lambda
\end{pmatrix}\), \(u \neq 0\), and all other entries on or above the block diagonal free. The restriction to the first plane is defective.\end{proof}

The Lean~4 formalization \cite{Lean} proves the uniform bound, its refinement by Jordan type and Corollary~2. It uses upper bounds from additive lattice averages in place of exact volume formulas. The differences are described in \texttt{PROOF-DIFFERENCES.md}.

\section{Measures and flags}

Write \(\mathbb{A} = \mathbb{A}_{\mathbb{Q}}\). On a rational vector space use additive adelic measure of covolume one on the rational points. Thus rational changes of coordinates, including direct sum decompositions, preserve measure. For a number field \(E\) of degree \(k\) put \(D = \left| \Delta_{E} \right|\). Write \(dx_{0}\) for product measure on \(\mathbb{A}_{E}\), with Lebesgue measure at real places, twice Lebesgue measure at complex places and mass one on the finite integer rings. Then \(d\alpha_{E} = D^{- \frac{1}{2}}dx_{0}\) has covolume one. Complex absolute values in modules are squared.

On \(H_{a} = \operatorname{GL}_{a}\left( \mathbb{A}_{E} \right)\) take Haar measure \(d\mu_{a}\) given locally by
\[
c_{a}(w)\left| {\det X} \right|_{w}^{- a}dX_{0},\quad c_{a}(w) = \prod_{\nu = 1}^{a}\left( 1 - q_{w}^{- \nu} \right)^{- 1}
\]
at a finite place of residue size \(q_{w}\), and by the same formula with \(c_{a}(w) = 1\) at infinity. Thus the finite maximal compacts have mass one. We take quotients by the right action of the subgroup and use counting measure on discrete subgroups. With \(t(h) = \left| {\det h} \right|_{\mathbb{A}_{E}}\) and scale measure \(\frac{dt}{t}\), the mass of the norm-one fibre of \(H_{a}/\operatorname{GL}_{a}(E)\) is
\[
V_{a}(E) = D^{\frac{a^{2}}{2}}\rho_{E}\prod_{\nu = 2}^{a}\zeta_{E}(\nu),\quad\rho_{E} = \operatorname{Res}_{s = 1}\zeta_{E}(s).
\]
This is the Tamagawa volume formula in the normalization of \cite[(1.15), (2.1)--(2.3)]{ref6}, after removing the global normalizing factor. For \(a = 1\) it is the analytic class number formula. We use \(\rho_{E}\ll_{k}\log^{k - 1}(3D)\) \cite{ref7} and \(\zeta_{E}(j) \leq {\zeta(j)}^{k}\) for \(j > 1\).

\noindent\textbf{The flag.} Order the primary components and within each take the successive kernels of powers of \(p_{i}(A)\), adjoining all earlier components. From now on use \(u\) to enumerate the layers. Write \(d_{u} = k_{i}r_{ij}\) for the dimensions of the successive quotients. The spaces in the flag are kernels of products of powers of the \(p_{i}(A)\). For integral matrices in the box their heights are between one and \(T^{O_{n}(1)}\), by taking exterior products of independent rows and removing their content.

For \(g \in G = \operatorname{GL}_{n}\left( \mathbb{A} \right)\) and a rational space \(W\), let \(H(g,W)\) be the product of the norms of the exterior product of a basis after applying \(g\). Use Euclidean norm at infinity and maximum norm elsewhere. The product formula makes the choice of rational basis immaterial. On a sufficiently small fixed real neighbourhood of the identity times the finite maximal compacts this height is comparable with \(H(1,W)\). The neighbourhood embeds in \(G/\operatorname{GL}_{n}({\mathbb{Q}})\) since rational matrices in the finite compacts belong to \(\operatorname{GL}_{n}({\mathbb{Z}})\).

Integrate over this quotient the sum over rational \(A\) of the given type, requiring \(gAg^{- 1}\) integral at every finite prime and of Frobenius norm at most \(C_{n}T\) at infinity. Require also \(T^{- C} \leq H(g,W) \leq T^{C}\) for every flag member, including the whole space. The integral dominates the count up to a dimensional factor by restriction to the neighbourhood above.

Unfold the sum over rational flags. We now integrate over \(G/P({\mathbb{Q}})\) with the standard flag, where \(P = MU\) is block upper triangular with diagonal \(M\) and unipotent radical \(U\). In \(g = \kappa mu\), with \(\kappa\) in the standard compact, the measure up to a dimensional constant is
\[
d\kappa dmdu\prod_{i < j}J_{ij},\quad J_{ij} = \left| {\det m_{i}} \right|_{\mathbb{A}}^{d_{j}}\left| {\det m_{j}} \right|_{\mathbb{A}}^{- d_{i}}.
\]
Indeed right translation by \(m'\) conjugates \(u\) by \(m'^{- 1}\) with modulus \(\prod J_{ij}(m')^{- 1}\). The local constant is one at finite places by testing the compact. First quotient \(U\left( \mathbb{A} \right)\) by \(U({\mathbb{Q}})\), then \(M\left( \mathbb{A} \right)\) by \(M({\mathbb{Q}})\), whose action on the former preserves volume. The heights are successive partial products of the determinant modules, so we may impose independent bounds \(T^{- C'} \leq \left| {\det m_{i}} \right|_{\mathbb{A}} \leq T^{C'}\).

Drop \(\kappa\) by invariance and majorize the test by the product of the corresponding block tests. Unfold the diagonal blocks, each a single rational orbit of multiplication \(B_{i}\) by \(\theta\) on \(E^{a}\), using an integral basis of \(\mathcal{O}_{E}\). This leaves \(m_{i} \in \operatorname{GL}_{ka}\left( \mathbb{A} \right)/\operatorname{GL}_{a}(E)\). Rational diagonal changes permute the rational off-diagonal entries and preserve adelic unipotent volume.

\section{Averaging the off-diagonal blocks}

We adapt the averaging over shears in \cite[\S3.1]{ref4}. Only the component commuting with the diagonal action survives the average. Here \(i,j\) index layers. For \(i < j\) decompose the rational matrix space as \(W \oplus V\), the image and kernel of \(F(X) = XB_{j} - B_{i}X\). This is a direct sum since \(F\) is semisimple. Write \(\pi\) for projection onto \(V\). For different primaries \(V = 0\), and within one primary \(V = M_{a,b}(E)\) for column lengths \(a \geq b\).

Write \(Z_{ij}\) for the rational off-diagonal entries before conjugation. Within a primary the adjacent projections \(z_{i} = \pi Z_{i,i + 1}\) have full column rank. Indeed the map induced by \(p(A)\) from one layer to the preceding one is injective by the kernel filtration. It equals \(p'(\theta)z_{i}\), by evaluating the divided difference of \(p\) on pairs of eigenvalues. Retain these rank conditions and allow all other entries to vary freely.

Integrate in decreasing order of the distance \(h = j - i\). In the quotient of \(U\) obtained by dropping distances greater than \(h\), the last layer is central. The sum is periodic on the right under rational unipotents since they permute the matrices and fix the adjacent projections. At distance \(h\) the entries of \(uAu^{- 1}\) have the form
\[
Z_{ij} + F\left( X_{ij} \right) + P_{ij},
\]
where \(X_{ij}\) is the corresponding entry of \(u\) and \(P_{ij}\) uses only smaller distances. Averaging \(X_{ij}\) modulo rational points gives Haar probability on \(W\left( \mathbb{A} \right)/W({\mathbb{Q}})\) by surjectivity. Summing the rational \(W\)-coordinate unfolds this to integration on \(W\left( \mathbb{A} \right)\), absorbing the \(W\)-part of the offset.

For \(h \geq 2\) we now have a function on the quotient truncated at \(h - 1\). Right multiplication by \(1 + v\), with \(v\) supported at distance \(h - 1\) and commuting with the diagonal, is central there. Hence it preserves the quotient measure. Lifting to distance \(h\) changes the projected offsets within a primary by
\[
\left( v_{j}z_{j + h - 1} - z_{j}v_{j + 1} \right)_{j},\quad v_{j} = v_{j,j + h - 1}.
\]
This is the commutator with the first off-diagonal, since \(v\) commutes with the diagonal. The displayed map is onto. Set the last variable to zero and solve backwards using left inverses of \(z_{j + h - 1}\). The map is rational, so averaging \(v\) modulo rational points gives uniform offsets on the product of the \(V\)-quotients. Here we translate the whole sum before integrating term by term. The lower entries are unchanged, and the rational \(V\)-sums unfold to full integrals. This proves the induction step. At distance one the offsets vanish.

Thus for each block we can extract the integral of its test on \(m_{i}Ym_{j}^{- 1}\), namely a dimensional constant times \(T^{d_{i}d_{j}}/J_{ij}\). All modular factors cancel. For adjacent blocks in one primary there remains the sum over full-rank rational points of the projected probability density on \(V\), obtained by normalizing the block test and integrating along \(W\).

\section{Averages over the centralizers}

Disintegrate \(m_{i} = c_{i}h_{i}\) over \(\operatorname{GL}_{ka}\left( \mathbb{A} \right)/H_{a}\) with fibre \(H_{a}/\operatorname{GL}_{a}(E)\) and measures induced by \S2. This is the product of the local quotient measures since the standard compacts intersect in the standard subgroup compacts in our integral basis. The diagonal tests depend only on \(c_{i}\). Choose \(\left| {\det c_{i,\infty}} \right| = 1\) by real scaling.

At a rational prime \(\ell\) put \(O = \mathcal{O}_{E} \otimes {\mathbb{Z}}_{\ell}\), \(R = {\mathbb{Z}}_{\ell}\lbrack\theta\rbrack\). The diagonal test says that \(L = c_{i,\ell}^{- 1}{\mathbb{Z}}_{\ell}^{ka}\) is \(R\)-stable. By right multiplication in the centralizer arrange \(OL = O^{a}\), since \(O\) is a product of discrete valuation rings. Then \(mO^{a} \subseteq L \subseteq O^{a}\) for \(m = \left\lbrack \mathcal{O}_{E}:{\mathbb{Z}}\lbrack\theta\rbrack \right\rbrack\). Hence
\[
1 \leq \prod_{\ell}\left| {\det c_{i,\ell}} \right|_{\ell} = \prod_{\ell}\left\lbrack O^{a}:L \right\rbrack \leq m^{ka}.
\]
The ambient determinant of \(h_{i}\) is the norm of its determinant over \(E\). We can therefore enlarge the determinant ranges to \(t_{i} = t\left( h_{i} \right) \in I = \left\lbrack T^{- B},T^{B} \right\rbrack\) for a dimensional \(B\).

For adjacent columns \(a \geq b\) of one primary let \(\varphi\) be the projected probability density from \S3 with \(c_{i},c_{j}\) in place of \(m_{i},m_{j}\), relative to \(\alpha_{E}^{ab}\). Use the actual section integrals to define its point values. The finite density is uniform on the projected lattice at each rational prime, which may couple places above that prime. The change \(Y \mapsto h_{i}Yh_{j}^{- 1}\) preserves \(W,V\). After normalization only its Jacobian on \(V\) remains. Thus the outstanding factor is
\[
B_{ij} = t_{i}^{b}t_{j}^{- a}\sum_{z \in M_{a,b}(E),\text{ rank }z = b}\varphi(h_{i}zh_{j}^{- 1}).
\]

\noindent\textbf{Unequal columns.} For \(a > b\) and fixed \(h_{j}\),
\[
\int_{t_{i} \in I}B_{ij}d\mu_{a}\left( h_{i} \right) = V_{a}(E)\int_{I}\frac{dt}{t}.
\]
This is the mean for linearly independent columns in \cite[(1.5)]{ref6}. We give the measure calculation since the field varies. Put \(c = a - b\). Unfold the single orbit of the first \(b\) columns of the identity. For almost every frame \(X\) choose a measurable completion \(s(X)\) of determinant one, integral outside finitely many places. Indeed the probability of deficient rank modulo \(w\) is \(O_{a}\left( q_{w}^{- c - 1} \right)\), summable over \(w\). Write
\[
h_{i} = s(X)\begin{pmatrix}
I_{b} & U \\
0 & Y
\end{pmatrix}.
\]
The last \(c\) columns undergo a change of determinant one for fixed \(X\). The measure is therefore
\[
\left( \prod_{\nu = c + 1}^{a}\zeta_{E}(\nu) \right)dX_{0}dU_{0}{t(Y)}^{- b}d\mu_{c}(Y),
\]
the Euler factors being \(c_{a}(w)/c_{c}(w)\). The factor \(t_{i}^{b}\) cancels \({t(Y)}^{- b}\). Modulo the rational stabilizer we reduce \(Y\) modulo \(\operatorname{GL}_{c}(E)\) and \(U\) modulo \(M_{b,c}(E)\), since rational right multiplication on \(U\) preserves volume. The latter quotient has volume \(D^{bc/2}\). The \(X\) integral of \(\varphi(Xh_{j}^{- 1})\) is \(D^{ab/2}t_{j}^{a}\). The formula follows from
\[
D^{(ab + bc)/2}V_{c}(E)\prod_{\nu = c + 1}^{a}\zeta_{E}(\nu) = V_{a}(E).
\]

\noindent\textbf{Equal columns.} When \(a = b\) the product in this calculation diverges. Unfold instead over \(\operatorname{GL}_{a}(E)\) and put \(x = h_{i}zh_{j}^{- 1}\). By bi-invariance,
\[
\int_{t_{i} \in I}B_{ij}d\mu_{a}\left( h_{i} \right) = \int_{t(x)t_{j} \in I}{t(x)}^{a}\varphi(x)d\mu_{a}(x).
\]
We claim that this is \(O_{n}\left( D^{a^{2}/2}\log^{k}(2T) \right)\) uniformly for \(t_{j} \in I\).

On the support of \(\varphi\) put \(Z = c_{i}xc_{j}^{- 1}\) and \(A_{s} = c_{s}B_{s}c_{s}^{- 1}\) for \(s = i,j\). Then \(Z\) is the projection of a matrix \(Y\) in the physical block test. For \(p(X) = \sum p_{s}X^{s}\) the divided difference identity gives
\[
p'\left( A_{i} \right)Z = \sum_{s \geq 1}p_{s}\sum_{u = 0}^{s - 1}A_{i}^{u}YA_{j}^{s - 1 - u}.
\]
The right side is integral at finite primes and polynomially bounded in \(T\) at infinity. Since \(\left| {\det p'\left( A_{i} \right)} \right| = \left| {\operatorname{disc}p} \right|^{a}\) over the rationals, the infinite determinant module of \(x\) is \(T^{O_{n}(1)}\) at most, and
\[
\prod_{w \mid \ell}\left| {\det x_{w}} \right|_{w} \leq \left| {\operatorname{disc}p} \right|_{\ell}^{- a}\left| {\det c_{j,\ell}} \right|_{\ell}/\left| {\det c_{i,\ell}} \right|_{\ell}.
\]
The product of these upper bounds is polynomially bounded. At \(\ell\) not dividing \(\operatorname{disc}p\) the projected lattice is the full integral lattice. Indeed \(R = O\), the identity gives integrality, and each integral \(O\)-linear map is its own preimage. A nonunit determinant there costs a factor at least \(\ell\). Since \(t(x) \geq T^{- 2B}\), all components above \(\ell > T^{A}\) belong to the standard maximal compacts for a sufficiently large dimensional \(A\) including all bad primes below the cutoff.

Retain only this compactness restriction. Write \(\varphi = D^{a^{2}/2}\prod_{v}\varphi_{v}\) with each factor of integral one for product additive measure at the rational place \(v\). Above the cutoff the local integrals equal one. Elsewhere \({t(x)}^{a}\) converts Haar measure to additive measure times the finite constants. Singular matrices are null at each of these finitely many places. This gives the bound
\[
D^{a^{2}/2}\prod_{\ell \leq T^{A}}\prod_{w \mid \ell}c_{a}(w)\ll_{n}D^{a^{2}/2}\log^{k}(2T)
\]
by Mertens' theorem. At bad primes the conversion precedes integration over the entire projected lattice.

Within each primary integrate from the first column to the last. Each variable then occurs in only one remaining factor, except the last, whose integral is \(V_{a}(E)\int_{I}\frac{dt}{t}\). This costs at most \(D^{a^{2}/2}\log^{O_{n}(1)}(2T)\) per column, uniformly in the orbital representatives.

\section{The finite orbital integrals}

For one column use \(O,R,L\) as in \S4 and put \(\lbrack O:R\rbrack = \ell^{\delta}\). The local integral of the diagonal test on \(\operatorname{GL}_{ka}\left( {\mathbb{Q}}_{\ell} \right)/\operatorname{GL}_{a}\left( E \otimes {\mathbb{Q}}_{\ell} \right)\) equals the number \(A_{a}(\ell)\) of \(R\)-stable lattices with \(OL = O^{a}\). Indeed the left compact orbits correspond to such lattices modulo \(\operatorname{GL}_{a}(O)\). Each orbit has measure \(1/\operatorname{vol}(\operatorname{Stab}L)\) by applying the quotient formula to the indicator of the ambient compact translated on the right by the representative. The stabilizer preserves the saturation, so this reciprocal is precisely the size of the lattice orbit.

\begin{lemma} We have \(A_{a}(\ell) \leq \ell^{a^{2}\delta}(1 + \delta)^{C_{n}}\).
\end{lemma}

\begin{proof} For \(\delta = 0\) there is just one lattice. Otherwise take \(a\) independent uniform columns in \(L\), forming \(g\). With probability bounded below in terms of \(n\),
\[
e = v_{\ell}\left( N\det g \right) \leq e_{n},
\]
where \(N\) is the local algebra norm and we may take \(e_{n} = 0\) for \(\ell > 2ka\). To see this, express the columns in a \({\mathbb{Z}}_{\ell}\)-basis of \(L\). For each field factor there is a choice giving a unit determinant in that factor by saturation. Thus the product of the norm polynomials is primitive and homogeneous of degree \(d = ka\). For \(\ell > 2d\) the polynomial zero bound modulo \(\ell\) suffices. Otherwise choose a unit coefficient of multi-index \(\alpha\). The forward difference of order \(\alpha\) at zero is this coefficient times \(\prod_{j}(\alpha_{j}!)\), since \(\sum_{j}\alpha_{j} = d\). Some value on the grid \(0,\ldots,d\) therefore has valuation at most \(v_{\ell}(d!)\). The entire residue class modulo \(\ell^{1 + v_{\ell}(d!)}\) works.

Put \(u = \left\lbrack O^{a}:L \right\rbrack\). Integrate \(u^{a}\) over the good matrices in \(L^{a}\) for ambient additive measure of mass one on \(M_{a}(O)\). Each lattice contributes at least a positive dimensional constant. Reverse the summation. For fixed good \(g\) we have \(gR^{a} \subseteq L\) and \(\left\lbrack O^{a}:gR^{a} \right\rbrack = \ell^{a\delta + e}\). If \(\left\lbrack L:gR^{a} \right\rbrack = \ell^{j}\) then \(u^{a} = \ell^{a^{2}\delta + ae - aj}\).

Applying \(g^{- 1}\) and dualizing bounds the number of choices by the number of \(R\)-submodules of index \(\ell^{j}\) in \(R^{a}\). Indeed on \(R = {\mathbb{Z}}_{\ell}\lbrack x\rbrack/(p)\) the coefficient of \(x^{k - 1}\) in a product gives a perfect associative pairing, with ones on the antidiagonal and zeros before it. This extends coordinatewise and reverses indices under lattice duality.

The additive quotient \(M\) has at most \(ka\) generators, hence at most \((j + 1)^{ka}\) possible types. For a fixed type choose an endomorphism for \(\theta\) and \(a\) module generators. Additive automorphisms act freely on these data and the orbits of valid choices correspond to kernels. Their number is at most
\[
\ell^{aj}\frac{\left| {\operatorname{End}M} \right|}{\left| {\operatorname{Aut}M} \right|} \leq 2^{ka}\ell^{aj}.
\]
Indeed modulo \(\ell\) a uniform endomorphism is block triangular by cyclic summand orders with independent uniform diagonal blocks. Invertibility is detected there, with probability at least \(2^{- ka}\). Summing the weighted bound over \(0 \leq j \leq a\delta + e_{n}\) proves the lemma, since \(\ell^{ae}\) is bounded.\end{proof}

Consequently the finite orbital integrals have product at most \(m^{a^{2}}{\tau(m)}^{C_{n}}\). For the regular case \(a = 1\) compare Yun \cite[Theorem 1.5]{ref8}.

\section{The real orbital integral}

For multiplication by \(\theta\) on \(E^{a}\) the real orbital integral is
\[
\ll_{n}T^{a^{2}k(k - 1)/2}\left| {\operatorname{disc}p} \right|^{- a^{2}/2}.
\]
We may work in embedding coordinates. The change of basis is a right translation in the ambient group and transports the centralizer with its prescribed Haar measure. It introduces no covolume factor.

Use one block for each real root and one for each conjugate pair. In the compact--diagonal--unipotent decomposition of \S2 commute the diagonal past the unipotent, cancelling the modulus. The centralizer now acts on the diagonal alone. For fixed diagonal representatives the map from the unipotent coordinates to the off-diagonal entries of the conjugate is triangular in order of increasing distance. For a pair of real irreducible factors \(q,r\) its diagonal differential is a Sylvester map with absolute determinant \(\left| {\operatorname{Res}(q,r)} \right|^{a^{2}}\) by diagonalization. The pair thus contributes at most
\[
O_{n}\left( T^{a^{2}\deg(q)\deg(r)} \right)/\left| {\operatorname{Res}(q,r)} \right|^{a^{2}}.
\]

Real linear factors leave no further integral. For a conjugate pair \(\alpha \pm i\beta\) write the block as \(\alpha I + \beta gJ_{0}g^{- 1}\), where
\[
J_{0} = \begin{pmatrix}
0 & - I \\
I & 0
\end{pmatrix},\quad g \in \operatorname{GL}_{2a}({\mathbb{R}}).
\]
Up to a permutation of the rows we can write
\[
g = \begin{pmatrix}
I & 0 \\
X & Y
\end{pmatrix}h,\quad h \in \operatorname{GL}_{a}({\mathbb{C}}),\quad\left| X_{ij} \right| \leq 1.
\]
Indeed, identify each row \((u,v)\) with \(u - iv\). Among the \(a \times a\) minors of the resulting complex matrix choose one of largest absolute value and move its rows to the top. The top rows form an invertible complex matrix since \(g\) is invertible. Let \(h\) be its real representation. The bottom rows have coordinates \(X - iY\) in this basis, bounded in modulus by one by Cramer's rule. In particular \(Y\) is invertible since \(g\) is.

For fixed top rows the change of variables on the bottom rows has Jacobian \(\left| {\det\limits_{\mathbb{R}}h} \right|^{a}\). Since \(\left| {\det g} \right| = \left| {\det Y} \right|\left| {\det\limits_{\mathbb{R}}h} \right|\), the remaining factor \(\left| {\det\limits_{\mathbb{R}}h} \right|^{- a}\) gives precisely the Haar density on the centralizer. The quotient measure is thus, up to a dimensional constant,
\[
\left| {\det Y} \right|^{- 2a}dXdY = dXd\left( Y^{- 1} \right),
\]
by invariance of Haar measure on \(\operatorname{GL}_{a}({\mathbb{R}})\) under inversion. The upper right block of \(gJ_{0}g^{- 1}\) in these coordinates is \(- Y^{- 1}\). The test bounds its entries by \(O_{n}\left( T/|\beta| \right)\), so the finitely many charts contribute \(O_{n}\left( \left( T/|\beta| \right)^{a^{2}} \right)\). Combining this with the pairwise resultants gives the claim, since the quadratic discriminant has absolute square root \(2|\beta|\).

\begin{proof}[Proof of Theorem 1] For each column the bounds of \S\S4--6 cancel by
\[
D^{a^{2}/2}m^{a^{2}}\left| {\operatorname{disc}p} \right|^{- a^{2}/2} = 1.
\]
The off-diagonal volumes of \S3 and the real integrals leave the exponent
\[
\sum_{u < v}d_{u}d_{v} + \sum_{i,j}r_{ij}^{2}k_{i}\left( k_{i} - 1 \right)/2 = \left( n^{2} - \sum_{i,j}k_{i}r_{ij}^{2} \right)/2.
\]
All losses are of the stated form.\end{proof}

\end{document}